\documentclass[11pt]{amsart}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage[dvipsnames]{xcolor}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=green!35!black,urlcolor=blue!50!black]{hyperref}
\hypersetup{pdftitle={Optimal unit inverse histories of the Collatz map: the cost of the first strict crossing is not uniformly bounded},pdfauthor={Yi Ni}}
\usepackage[capitalise,nameinlink]{cleveref}

\DeclareUrlCommand\file{\urlstyle{tt}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\crefname{lemma}{Lemma}{Lemmas}
\crefname{proposition}{Proposition}{Propositions}
\crefname{corollary}{Corollary}{Corollaries}
\crefname{remark}{Remark}{Remarks}
\crefname{definition}{Definition}{Definitions}
\crefname{example}{Example}{Examples}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Zt}{\mathbb{Z}_2}
\newcommand{\Ostar}{O^{*}}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\ceil}[1]{\lceil #1\rceil}
\newcommand{\En}{\mathcal{E}}
\newcommand{\osc}{\operatorname{osc}}
\newcommand{\Tm}{T_{-}}
\newcommand{\QU}{\textup{(Q)}}
\newcommand{\QO}{\textup{(Q$_1$)}}
\begin{document}

\title[Unbounded first-crossing costs]{Optimal unit inverse histories of the Collatz map: the cost of the first strict crossing is not uniformly bounded}

\author{Yi Ni}
\address{Carnegie Mellon University (M.S.\ program in Electrical and Computer Engineering), Pittsburgh, PA, USA}
\email{yini@andrew.cmu.edu}

\date{January 2027}


\begin{abstract}
Let $U(x)=(3x+1)/2^{v_2(3x+1)}$ be the accelerated Collatz map on the positive integers prime to $6$. For such an endpoint $y$ and a depth $m$, let $X_m(y)$ be the source of the $m$-step $U$-history ending at $y$ that maximises the energy $\sum\log(1+1/(3x))$ over the points it reads, among histories whose source is prime to $6$; this is a variant, with exact depth and unit sources, of the energy-maximising inverse histories of Y.~Wang. Comparing the short clocks of the optimal sources at successive depths with the true orbit of $X_m(y)$ defines, whenever the optimal sources jump at the first step, a first strict crossing time $\tau$, a jump cost $J_\tau$ and a budget $B_\tau\ge1$. We prove that no constant $C$ satisfies $J_\tau\le CB_\tau$ for all $y$ and $m$: for every sufficiently large $r$ there are a depth $m\in(0.8r,4r]$ and endpoints $y$ with $B_\tau\in\{1,2,3\}$ and $J_\tau>10^{-6}\ln r$. The proof combines a counting construction with dyadic markers $p/2^r$, a comparison of all competing histories through the $2$-adic parity vectors of $x\mapsto(3x\pm1)/2$, and an integer potential-function certificate on $1458$ states that bounds the upper tail of the short clock of optimal sources. The theorem is an existence result; the threshold implied by its constants is far beyond computation. For $B_\tau=1$ the bound $J_\tau\le5$ fails (examples with $J_\tau=6$ at depth $13$ and $J_\tau=12$ at depth $16$), and whether $J_\tau$ is bounded there remains open. Nothing here bears directly on the Collatz conjecture.
\end{abstract}

\maketitle

% =====================================================================
\section{Introduction}\label{sec:intro}

\subsection{Setting}
Let $\Ostar=\{x\in\Z_{>0}:\gcd(x,6)=1\}$; its elements are called \emph{units}. For odd $x>0$ put $e(x)=v_2(3x+1)$ and $U(x)=(3x+1)/2^{e(x)}$. A \emph{history of depth $k$} ending at $y\in\Ostar$ is a unit $z$ with $U^k(z)=y$; its \emph{short clock} is $S=\sum_{j<k}e(U^jz)$ and its \emph{energy} is $\En_k(z)=\sum_{j<k}\log\bigl(1+1/(3U^jz)\bigr)$. Precise conventions are in \cref{sec:setup}.

Inverse histories that maximise energy were introduced by Wang~\cite{Wang2026}, in the setting of histories of \emph{at most} $n$ accelerated steps from \emph{all} positive odd sources. We use a variant: sources must be units and the depth is exact. For $y\in\Ostar$ and $m\ge0$ there is exactly one history of depth $m$ ending at $y$ of maximal energy (\cref{lem:opt}); let $X_m(y)$ be its source and $V_m(y)$ its short clock.

Fix $m\ge1$ and $y$. The optimal sources $x_i=X_{m-i}(y)$ for the same endpoint and decreasing depth do not form a path of $U$ in general. Either $x_{i+1}=U(x_i)$, or $x_{i+1}$ lies on another branch of the inverse tree and the clock increment $s_i=V_{m-i}(y)-V_{m-i-1}(y)$ is negative (\cref{lem:adjacent}); we call the latter a \emph{jump}. The true orbit $z_i=U^i(x_0)$ has exponents $a_i=e(z_i)$, and
\[
R_t=\sum_{i<t}(a_i-s_i)
\]
compares the clock of the true orbit with the increments of the optimal clocks. If $s_0<0$, then $R_t<0$ for some $t<m$ (\cref{prop:crossing}), and the \emph{first strict crossing} is $\tau=\min\{t\ge1:R_t<0\}$. Up to $\tau$ we record the \emph{jump cost} and the \emph{budget}
\[
J_\tau=\sum_{\substack{i<\tau\\ s_i<0}}(1-s_i),\qquad B_\tau=\sum_{i<\tau}(s_i-1)\ \ (\ge1).
\]
The first strict crossing $\tau$ is a different notion from the first coefficient crossing of Terras's coefficient stopping time~\cite{Terras1976}, the least $t\ge1$ with $3^{m_t}<2^t$, where $m_t$ is the number of odd terms among the first $t$ terms of the orbit of the starting value under the map $x\mapsto x/2$ ($x$ even), $x\mapsto(3x+1)/2$ ($x$ odd); that crossing is studied, for example, in~\cite{Winkler2027,DeJesus2611}.

\subsection{Two questions}
Within the project of which this note is a part, the following two questions were asked, as a possible way to control optimal histories along hypothetical non-trivial orbits.
\begin{description}[leftmargin=2.2em,style=sameline]
\item[\QU] \emph{Uniform cost question.} Is there a constant $C$ such that $J_\tau\le C\,B_\tau$ for all $y\in\Ostar$ and $m\ge1$ with $s_0<0$?
\item[\QO] \emph{Budget-one question.} Is $\sup\{J_\tau: B_\tau=1\}$ finite? In particular, is $J_\tau\le5$ whenever $B_\tau=1$?
\end{description}
An exhaustive computation over all unit classes of depth $m\le12$, made earlier in the project, found $J_\tau/B_\tau\le5$; this suggested the constant $5$ in \QO.

\subsection{Results}
Throughout, $\ln$ and $\log$ denote the natural logarithm.

\begin{theorem}\label{thm:main}
There is an integer $r_0$ with the following property. For every integer $r\ge r_0$ there are an integer $m$ with $0.8r<m\le4r$ and a residue class $\mathcal C$ of units modulo $3^{m+1}$ such that, for every odd positive integer $y\in\mathcal C$, the sample $(m,y)$ has $s_0<0$ and its first strict crossing satisfies
\[
a_0=\dots=a_{\tau-1}=1,\qquad B_\tau\in\{1,2,3\},\qquad J_\tau\ \ge\ 1-s_0\ >\ 10^{-6}\ln r .
\]
\end{theorem}

The depth $m$ and the class $\mathcal C$ depend on $r$ and on a dyadic marker $A$ chosen in the proof (\cref{sec:proof}). The theorem does not say which of the values $1,2,3$ the budget $B_\tau$ takes. Since $B_\tau+J_\tau\le3\tau$ (\cref{prop:crossing}), also $\tau\to\infty$ along the family.

\begin{corollary}\label{cor:main}
Question~\QU\ has a negative answer: $\sup J_\tau/B_\tau=\infty$ over all samples with $s_0<0$. Moreover, there is $b\in\{1,2,3\}$ with $\sup\{J_\tau:B_\tau=b\}=\infty$. Which $b$ has this property is open.
\end{corollary}

\begin{proof}
Given $C$, take $r\ge r_0$ with $10^{-6}\ln r>3C$; then $J_\tau/B_\tau\ge J_\tau/3>C$. For the second claim, one value $b\in\{1,2,3\}$ occurs as $B_\tau$ for infinitely many $r$.
\end{proof}

\begin{remark}[Scope]\label{rem:scope}
(i) \Cref{thm:main} is an existence result, and it cannot be made effective with the constants of its proof in any useful sense. A rough evaluation of the two counting steps (\cref{rem:effective}) shows that they first guarantee a surviving marker only when $\ln r$ is of order $3.7\times10^6$; at that scale the theorem guarantees only $J_\tau>3.7$, and a guarantee $J_\tau>12$, a value already seen at depth~$16$, would need $\ln r>1.2\times10^{7}$. The large values of $J_\tau$ known explicitly come from finite computations (\cref{sec:budget}), not from the theorem.
(ii) The samples are finite windows: the endpoint $y$, the depth $m$ and the source $X_m(y)$ change with $r$. No fixed orbit and no divergent trajectory is constructed, and nothing is claimed about the Collatz conjecture.
(iii) The energy maximiser is in general neither the least source nor the history of least short clock (\cref{ex:controls}).
\end{remark}

For the budget-one question we record the following.

\begin{proposition}\label{prop:budget}
\textup{(a)} The bound $J_\tau\le5$ at $B_\tau=1$ is false: the samples $(m,y)=(13,318203)$ and $(16,5439299)$ have $(\tau,J_\tau,B_\tau)=(7,6,1)$ and $(10,12,1)$. \textup{(b)} On samples with $B_\tau=1$, $J_\tau$ is bounded if and only if $\tau$ is bounded. Whether $J_\tau$ is bounded on samples with $B_\tau=1$ is open.
\end{proposition}

Part~(a) corrects the earlier screening of the project mentioned above; \QO\ does not come from the literature. \Cref{thm:main} does not settle \QO, since it does not fix $B_\tau=1$ (\cref{rem:whichb}).

\subsection{Relation to other work}
The framework of energy-maximising inverse histories is due to Wang~\cite{Wang2026}. In his setting one maximises over histories of at most $n$ accelerated steps from all positive odd sources, so multiples of $3$ are allowed and the depth is not fixed; his Lemma~2.2 and Proposition~2.3 contain the recursion, periodicity, uniqueness and prefix comparison that we adapt in \cref{lem:opt}(b)--(e), and the last inequality of his Lemma~2.4 is, in his setting, the inequality of \cref{lem:adjacent}. In our variant, prepending a unit parent always increases the optimal intercept (\cref{lem:opt}(f)), so that inequality holds at every exact depth. The first strict crossing, the costs $J_\tau$ and $B_\tau$, and the questions \QU\ and \QO\ do not occur in~\cite{Wang2026}. The product $\prod3x/(3x+1)=e^{-\En}$ along a whole orbit that reaches $1$ appears earlier, without optimisation over histories, as the ``orbit steadiness'' of Sigg~\cite{Sigg2020}. Weaver~\cite{Weaver1,Weaver108} studied minimal sources and bounded terminal words in Collatz inverse trees; minimal sources and energy-maximising sources differ in general (\cref{ex:controls}). A different optimisation, the least number of halvings at a fixed number of odd steps, is studied in~\cite{rStation370}, where a saving is shown to disappear after a longer opening. The number of paths needed to cover the minimisers of the division count across depths is studied in~\cite{rStation330}. That the least source and the least number of halvings select different histories at exact depth is shown in~\cite{FrosioRoncalli2026}. Parity vectors~\cite{Terras1976,Everett1977,Lagarias1985} are the basic tool of \cref{sec:parity}, and the tail bound of \cref{sec:drift} uses the Azuma--Hoeffding inequality~\cite{Hoeffding1963,Azuma1967}.

A statement equivalent to \cref{thm:main} or to \cref{prop:budget}(a) was not found in the sources checked on 3~January 2027: the works on Hexagon returned by Collatz-related queries, the titles of the Collatz working papers on rStation (about twenty-five of them read in detail), queries to arXiv, title queries to Zenodo, repository searches on GitHub and the public ProofAtlas page on the Collatz conjecture. This is not a claim of priority.

\subsection{Status of verification}\label{sec:status}
No part of this note has been formalised in a proof assistant or refereed. The argument was checked by two readers other than its author, both AI systems, the second of them line by line (see the statement on AI use at the end). The certificate of \cref{sec:certificate}, the examples of \cref{prop:budget}(a) and the exhaustive data of \cref{sec:budget} were recomputed by programs written independently from the definitions (\cref{sec:repro}).

\subsection{Organisation}
\Cref{sec:setup} sets up optimal histories and first strict crossings. \Cref{sec:parity} proves the parity-vector lemma that realises short words by true orbits. \Cref{sec:drift} bounds the upper tail of the optimal short clock by a finite certificate. \Cref{sec:proof} proves \cref{thm:main}. \Cref{sec:remarks} discusses effectivity and the value of $B_\tau$, \cref{sec:budget} the budget-one question, and \cref{sec:repro} reproducibility.

% =====================================================================
\section{Optimal unit histories and first strict crossings}\label{sec:setup}

\subsection{Conventions}
Write $\lambda=3/2$. For odd $x>0$, $e(x)=v_2(3x+1)\ge1$ and $U(x)=(3x+1)/2^{e(x)}$ is odd and prime to $3$. The orbit continues through $1$: $U(1)=1$ with $e(1)=2$. The \emph{odd clock} counts $U$-steps. A history of depth $k$ with source $z$ \emph{reads} the $k$ inputs $z,U(z),\dots,U^{k-1}(z)$; the endpoint $U^k(z)$ is not read. Its exponents are $e_j=e(U^jz)$ $(j<k)$ and its short clock is $S=\sum_{j<k}e_j$, the number of steps of the short map $T$ of \cref{sec:parity} along the same segment. The empty history ($k=0$) has $z=y$, $S=0$ and energy $0$. Since $3\nmid U(x)$ for every odd $x$, a history of depth $k\ge1$ consists of units as soon as its source is a unit.

From $U^{j+1}z=3U^jz\,(1+1/(3U^jz))/2^{e_j}$ we get $y/z=3^k2^{-S}\prod_{j<k}(1+1/(3U^jz))$, hence
\begin{equation}\label{eq:energy}
\En_k(z)=\log\frac{2^Sy}{3^kz}=\log\frac{y}{y-\beta},\qquad \beta:=y-3^k2^{-S}z,
\end{equation}
where $\beta$ is the \emph{intercept} of the history. For fixed $k$ and $y$, maximising the energy, maximising the intercept and minimising $z/2^S$ are the same.

\begin{lemma}[Word maps]\label{lem:words}
For $e\ge1$ put $f_e(x)=(3x+1)/2^e$. For an exponent word $w=(e_0,\dots,e_{k-1})$ put $F_w=f_{e_{k-1}}\circ\dots\circ f_{e_0}$ and $S(w)=\sum e_j$. Then $F_w(x)=3^k2^{-S(w)}x+\beta(w)$ with $\beta(w)=F_w(0)$, and:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\beta(w,e)=(1+3\beta(w))/2^{e}$; if $k\ge1$, then $2^{S(w)}\beta(w)$ is an odd integer; and $0\le\beta(w)\le\lambda^k-1$.
\item If $w=w_1w_2$ with $w_2$ of length $k_2$, then $\beta(w)=3^{k_2}2^{-S(w_2)}\beta(w_1)+\beta(w_2)$.
\item A history with exponent word $w$ and source $z$ ends at $y=F_w(z)$, and its intercept is $\beta(w)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $F_{(w,e)}=f_e\circ F_w$ gives the recursion. If $N=2^{S(w)}\beta(w)$, then $2^{S(w)+e}\beta(w,e)=3N+2^{S(w)}$, which is odd when $N$ is odd and $S(w)\ge1$, and equals $1$ for $k=0$. The upper bound follows by induction from $(1+3\beta)/2^e\le(1+3(\lambda^{k}-1))/2=\lambda^{k+1}-1$. (b) and (c) are immediate.
\end{proof}

\subsection{Optimal sources}

\begin{lemma}[Optimal unit histories; cf.~{\cite[Lemma~2.2 and Prop.~2.3]{Wang2026}}]\label{lem:opt}
Let $y\in\Ostar$ and $k\ge0$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The unit $U$-preimages of $y$ are the numbers $(2^ay-1)/3$ with $a\ge1$ and $2^ay\equiv4$ or $7\pmod 9$, and $e\bigl((2^ay-1)/3\bigr)=a$. Such $a$ are called \emph{legal at $y$}; they depend only on $y\bmod9$, and the least legal $a$ is $2,1,2,3,4,1$ for $y\equiv1,2,4,5,7,8\pmod9$.
\item Among the histories of depth $k$ ending at $y$ exactly one maximises the intercept (equivalently the energy). Denote its source by $X_k(y)$, its short clock by $V_k(y)$ and its intercept by $H_k(y)$. One has $H_0(y)=0$ and
\[
H_k(y)=\max_{a\text{ legal at }y}\frac{1+3H_{k-1}\bigl((2^ay-1)/3\bigr)}{2^a}\qquad(k\ge1).
\]
\item Every initial segment of an optimal history is optimal: if $0\le j\le k$ and $t=U^jX_k(y)$, then $X_j(t)=X_k(y)$.
\item For $k\ge1$: $1/16\le H_k(y)\le\lambda^k-1$, and every exponent of the optimal history of depth $k$ is at most $k+4$.
\item The optimal exponent word, $H_k(y)$ and $V_k(y)$ depend only on $y\bmod3^{k+1}$, and $X_k(y)=2^{V_k(y)}(y-H_k(y))/3^k$.
\item $H_{k+1}(y)>H_k(y)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $z=(2^ay-1)/3$ is an integer prime to $3$ if and only if $2^ay\equiv1\pmod3$ and $2^ay\not\equiv1\pmod9$, that is $2^ay\equiv4,7\pmod9$; then $z$ is odd and $3z+1=2^ay$ with $y$ odd, so $e(z)=a$. As $2$ has order $6$ modulo $9$, the least legal exponents are as stated.

(b) and (d) By induction on $k$. A history of depth $k\ge1$ is a history of depth $k-1$ ending at some $v=(2^ay-1)/3$ followed by the step $v\to y$ with legal $a$; by \cref{lem:words}(a) its intercept is $(1+3\beta')/2^a\le(1+3H_{k-1}(v))/2^a$. Since some legal $a\le4$ exists, the right side of the recursion is at least $1/16$; since $(1+3H_{k-1}(v))/2^a\le(3\lambda^{k-1}-2)/2^a<2\lambda^k/2^{k+5}<1/16$ for $a\ge k+5$, the maximum is over finitely many $a\le k+4$ and is attained. Uniqueness: by \cref{lem:words}(a) an intercept of a history of depth $k\ge1$ has the form $N/2^S$ with $N$ odd, so two histories with the same intercept have the same $S$, hence by \eqref{eq:energy} the same source, hence the same history. The bound on all exponents of the optimal history follows from (c) applied at every intermediate point.

(c) By \cref{lem:words}(b) the intercept of a history is an increasing function of the intercept of its initial segment of depth $j$ (the final segment being fixed), so a better initial segment ending at $t$ would give a better history ending at $y$.

(e) The legal exponents depend on $y\bmod9$, and $(2^ay-1)/3\bmod3^k$ depends on $y\bmod3^{k+1}$; induct on $k$. The formula for $X_k(y)$ is \eqref{eq:energy}.

(f) Prepend to the optimal history of depth $k$ a legal parent $p$ of $z=X_k(y)$, with $z=(3p+1)/2^a$: from $y=3^k2^{-S}z+H_k(y)$ we get $y=3^{k+1}2^{-S-a}p+H_k(y)+3^k2^{-S-a}$, so the new intercept exceeds $H_k(y)$.
\end{proof}

Part (a) is the classical description of predecessors~\cite{Lagarias1985}. Parts (b), (d) and (e) are the exact-depth, unit-source versions of~\cite[Lemma~2.2]{Wang2026} (recursion, lower bound and finite range of exponents, periodicity, uniqueness through odd parts), with the same proofs; part (c) is~\cite[Prop.~2.3]{Wang2026} in our setting.

\begin{lemma}[Adjacent depths; cf.~{\cite[Lemma~2.4]{Wang2026}}]\label{lem:adjacent}
Fix $m\ge1$ and $y\in\Ostar$, and put $x_i=X_{m-i}(y)$ $(0\le i\le m)$, $s_i=V_{m-i}(y)-V_{m-i-1}(y)$ and $\gamma_i=2^{s_i}x_{i+1}-3x_i$ $(0\le i<m)$. Then $0<\gamma_i\le1$, that is,
\begin{equation}\label{eq:adjacent}
3x_i<2^{s_i}x_{i+1}\le3x_i+1 .
\end{equation}
If $s_i\ge0$, then $s_i\in\{1,2,3,4\}$, $x_{i+1}=U(x_i)$, $s_i=e(x_i)$ is the least legal exponent at $x_{i+1}$, and $\gamma_i=1$ (a \emph{direct edge}). If $s_i=-h<0$, then $x_{i+1}=3\cdot2^hx_i+b$ with $b$ odd, $3\nmid b$ and $0<b<2^h$, and $\gamma_i=b/2^h<1$ (a \emph{jump}; $x_{i+1}$ is not $U(x_i)$). In particular $k\le V_k(y)\le4k$ for all $k$.
\end{lemma}

\begin{proof}
Let $p$ be the legal parent of $x_{i+1}$ with the least exponent $a$. Prepending it to the optimal history of depth $m-i-1$ gives a history of depth $m-i$ with value $p/2^{V_{m-i-1}+a}<x_{i+1}/(3\cdot2^{V_{m-i-1}})$; optimality of $x_i$ gives $x_i/2^{V_{m-i}}\le p/2^{V_{m-i-1}+a}$, whence $3x_i<2^{s_i}x_{i+1}$. Deleting the first step of the optimal history of depth $m-i$ leaves a history of depth $m-i-1$ from $U(x_i)$ with clock $V_{m-i}-e(x_i)$; optimality of $x_{i+1}$ gives $x_{i+1}/2^{V_{m-i-1}}\le(3x_i+1)/2^{V_{m-i}}$, that is $2^{s_i}x_{i+1}\le3x_i+1$.

If $s_i\ge0$, the integer $2^{s_i}x_{i+1}$ lies in $(3x_i,3x_i+1]$, so it equals $3x_i+1$; $s_i=0$ is impossible because $x_{i+1}$ is odd. So $x_{i+1}=U(x_i)$ and $s_i=e(x_i)$. If a legal exponent $a<s_i$ existed at $x_{i+1}$, its parent $p$ would satisfy $p/2^a=x_{i+1}/3-1/(3\cdot2^a)<x_{i+1}/3-1/(3\cdot2^{s_i})=x_i/2^{s_i}$, contradicting the optimality of $x_i$. Hence $s_i\le4$ by \cref{lem:opt}(a). If $s_i=-h<0$, \eqref{eq:adjacent} reads $3\cdot2^hx_i<x_{i+1}\le3\cdot2^hx_i+2^h$; since $x_{i+1}$ is odd and prime to $3$, so is $b=x_{i+1}-3\cdot2^hx_i$, and $b\ne2^h$. Finally $V_m(y)=\sum_{i<m}s_i\le4m$.
\end{proof}

With $k=m-i$, \eqref{eq:adjacent} reads $0<2^{V_k(y)}\bigl(y-H_{k-1}(y)\bigr)/3^k-x_i\le1/3$. In Wang's setting this is the last inequality of~\cite[Lemma~2.4, (14)]{Wang2026}, whose upper bound is also proved by deleting the first step~\cite[Prop.~2.3]{Wang2026}. The integrality argument for $s_i\ge0$ is the one in the proof of~\cite[Prop.~7.3]{Wang2026}.

\subsection{First strict crossings}

\begin{definition}\label{def:crossing}
In the situation of \cref{lem:adjacent}, let $z_i=U^i(x_0)$ and $a_i=e(z_i)$ be the true orbit of $x_0=X_m(y)$ (so $z_m=y$), and for $0\le t\le m$ put
\[
R_t=\sum_{i<t}(a_i-s_i),\quad J_t=\sum_{\substack{i<t\\ s_i<0}}(1-s_i),\quad B_t=\sum_{i<t}(s_i-1),\quad d_t=2^{R_t}z_t-x_t .
\]
The pair $(m,y)$ is a \emph{sample}. If $s_0<0$, its \emph{first strict crossing} is $\tau=\min\{t\ge1:R_t<0\}$; note that $R_t=0$ does not count. We write $W_k(y)=V_k(y)-k$.
\end{definition}

\begin{proposition}\label{prop:crossing}
Let $(m,y)$ be a sample.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $R_0=R_m=0$, $d_0=d_m=0$ and $2^{s_i}d_{i+1}=3d_i+2^{R_i}-\gamma_i$ for $0\le i<m$.
\item If $s_0<0$, then $\tau$ exists, $1\le\tau\le m-1$, $-3\le R_\tau\le-1$, $d_i>0$ for $1\le i\le\tau$, and $B_\tau=\sum_{i<\tau}(a_i-1)-R_\tau\ge1$.
\item $B_t+J_t=\sum_{i<t,\,s_i\ge2}(s_i-1)\le3t$.
\item $B_\tau=1$ if and only if $a_0=\dots=a_{\tau-1}=1$ and $R_\tau=-1$.
\item If $a_0=\dots=a_{t-1}=1$, then $R_i=W_{m-i}(y)-W_m(y)$ for $0\le i\le t$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) $\sum_{i<m}a_i$ is the short clock of $x_0$, which is $V_m(y)=\sum_{i<m}s_i$, so $R_m=0$; $d_0=z_0-x_0=0$ and $d_m=y-y=0$. Using $R_{i+1}=R_i+a_i-s_i$ and $2^{a_i}z_{i+1}=3z_i+1$,
\[
2^{s_i}d_{i+1}=2^{R_i}(3z_i+1)-(3x_i+\gamma_i)=3d_i+2^{R_i}-\gamma_i .
\]
(b) If $s_0<0$, then $\gamma_0<1$ by \cref{lem:adjacent}, so $2^{s_0}d_1=1-\gamma_0>0$. If $R_1,\dots,R_{m-1}\ge0$, then $2^{R_i}\ge1\ge\gamma_i$ and induction gives $d_{i+1}>0$ up to $i=m-1$, contradicting $d_m=0$. Hence $\tau\le m-1$ exists, and the same induction gives $d_i>0$ for $i\le\tau$. As $R_{\tau-1}\ge0$, $a_{\tau-1}\ge1$ and $s_{\tau-1}\le4$, we get $R_\tau\ge-3$. The formula for $B_\tau$ is the definition of $R_\tau$ rearranged, and $B_\tau\ge0+1$. (c) $s_i\ne0$, and the terms with $s_i<0$ cancel; each $s_i\le4$. (d) follows from (b). (e) In this range $R_i=i-\sum_{j<i}s_j=i-(V_m-V_{m-i})$.
\end{proof}

\begin{example}[Controls]\label{ex:controls}
(i) The histories of depth $2$ ending at $19$ with $S\le6$ are $67\to101\to19$ (exponents $1,4$) and $133\to25\to19$ (exponents $4,2$); every other one has $S\ge7$, hence by \eqref{eq:energy} and \cref{lem:words}(a) a source at least $(19-5/4)\cdot2^7/9>252$. So the first history has the least source and the largest multiplier $3^22^{-S}$. But its intercept is $5/32$, while the second has intercept $19/64$, which is $H_2(19)$ by the recursion of \cref{lem:opt}(b) ($H_1(25)=1/16$, $H_1(101)=1/2$, and the legal exponents at $19$ are $2,4,8,10,\dots$); so $X_2(19)=133$.
(ii) For $(m,y)=(4,19)$ the optimal sources are $(x_0,\dots,x_4)=(59,709,133,25,19)$, while $U(59)=89$: here $s_0=-2$ and $x_1=3\cdot4\cdot59+1$. This sample has $(\tau,J_\tau,B_\tau)=(3,3,3)$.
\end{example}

% =====================================================================
\section{Short words and parity vectors}\label{sec:parity}

Let $T(x)=x/2$ for even $x$ and $T(x)=(3x+1)/2$ for odd $x$, and let $\Tm(x)=x/2$ for even $x$ and $\Tm(x)=(3x-1)/2$ for odd $x$; both extend to the $2$-adic integers $\Zt$, and $\Tm(x)=-T(-x)$. A \emph{short word} is a finite word $u=u_0u_1\cdots u_{n-1}$ over $\{0,1\}$, read from the left; $\abs{u}=n$ and $\abs{u}_1$ is the number of ones. Put $f_0(x)=g_0(x)=x/2$, $f_1(x)=(3x+1)/2$, $g_1(x)=(3x-1)/2$, and
\[
F_u=f_{u_{n-1}}\circ\dots\circ f_{u_0},\qquad G_u=g_{u_{n-1}}\circ\dots\circ g_{u_0},\qquad G_u(x)=-F_u(-x).
\]
These are affine maps of $\mathbb Q$ with slope $3^{\abs u_1}2^{-\abs u}$; put $\beta(u)=F_u(0)$. If $t_0<\dots<t_{\ell-1}$ are the positions of the ones in $u$ (counted from $0$), an induction on $n$ gives
\begin{equation}\label{eq:numerator}
2^nF_u(x)=3^{\ell}x+\sum_{j<\ell}3^{\ell-1-j}2^{t_j}.
\end{equation}
An exponent word $(e_0,\dots,e_{k-1})$ corresponds to the short word $1\,0^{e_0-1}\,1\,0^{e_1-1}\cdots1\,0^{e_{k-1}-1}$, of length $S=\sum e_j$, with $k$ ones and first letter $1$; the two maps $F$ agree, so the two notations $\beta(\cdot)$ agree. Conversely every short word with first letter $1$ arises in this way. The induction of \cref{lem:words}(a), with $f_0(x)\le f_1(x)$ for $x\ge0$, gives
\begin{equation}\label{eq:shortbound}
0\le\beta(u)\le\lambda^{\abs u}-1\qquad\text{for every short word }u.
\end{equation}

\begin{lemma}[Parity vectors]\label{lem:parity}
Let $u\in\{0,1\}^n$ and $x\in\Zt$. Put $x_0=x$ and $x_{j+1}=f_{u_j}(x_j)$ for $j<n$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $x_j\equiv u_j\pmod 2$ for all $j<n$, then all $x_j$ lie in $\Zt$ and $F_u(x)=x_n=T^n(x)$.
\item Otherwise, let $j_0$ be the least $j$ with $x_j\not\equiv u_j\pmod2$. Then $v_2(F_u(x))=-(n-j_0)<0$.
\end{enumerate}
The same holds with $f$, $F$ and $T$ replaced by $g$, $G$ and $\Tm$. In particular, $F_u(x)\in\Zt$ if and only if the first $n$ parities of the $T$-orbit of $x$ are $u_0,\dots,u_{n-1}$.
\end{lemma}

This is the classical fact that the first $n$ parities of the $T$-orbit of $x$ depend only on $x\bmod2^n$ and that every parity vector occurs~\cite{Terras1976,Everett1977,Lagarias1985}; we need the form with the valuation and prove it.

\begin{proof}
(a) On $x\equiv u_j\pmod2$ the letter $f_{u_j}$ is the branch of $T$ that $T$ uses, and it maps $\Zt$ into $\Zt$. (b) Up to $j_0$ we are in case (a), so $x_{j_0}\in\Zt$. If $u_{j_0}=0$ and $x_{j_0}$ is odd, then $v_2(x_{j_0}/2)=-1$; if $u_{j_0}=1$ and $x_{j_0}$ is even, then $3x_{j_0}+1$ is odd and $v_2((3x_{j_0}+1)/2)=-1$. If $v_2(t)=-w<0$, then $v_2(t/2)=-w-1$, and $v_2(3t+1)=-w$ so $v_2((3t+1)/2)=-w-1$. Hence the valuation decreases by exactly $1$ at each of the remaining $n-j_0$ letters. The same computation applies to $g_0,g_1$ and $\Tm$, with $3t-1$ in place of $3t+1$.
\end{proof}

\begin{corollary}[Realisation of exponent words]\label{cor:realise}
Let $w=(e_0,\dots,e_{k-1})$ be an exponent word with $k\ge1$. If $x$ is an odd positive integer with $3\nmid x$ and $F_w(x)=y$ is an odd integer, then $e(U^jx)=e_j$ for $j<k$ and $U^k(x)=y$; that is, $x$ is the source of a history of depth $k$ ending at $y$ with exponent word $w$, short clock $S(w)$ and intercept $\beta(w)$.
\end{corollary}

\begin{proof}
Let $u$ be the short word of $w$. Since $F_u(x)=y\in\Z$, \cref{lem:parity} shows that the $T$-orbit of $x$ has parities $u$ and $T^{S(w)}(x)=y$. Consider the block $1\,0^{e_j-1}$ of $u$: it starts at an odd point $x'$ (letter $1$), applies $(3x'+1)/2$ and then $e_j-1$ halvings of even numbers, and ends at an odd number, because the next letter is $1$ or, for the last block, the endpoint $y$ is odd. So the block is one $U$-step with $e(x')=e_j$. The last assertions follow from \cref{lem:words}(c).
\end{proof}

% =====================================================================
\section{The upper tail of the optimal short clock}\label{sec:drift}

\subsection{States and predictions}
Let $\Omega$ be the set of residues modulo $3^7$ prime to $3$; $\abs\Omega=1458$. Each $\omega\in\Omega$ has three \emph{lifts} $\tilde\omega\in\{\omega,\omega+3^7,\omega+2\cdot3^7\}$ modulo $3^8$. By \cref{lem:opt}(e) the following are well defined on residues: for a lift $\tilde\omega$ of $\omega$,
\[
\hat s(\tilde\omega)=V_7(\tilde\omega)-V_6(\omega),\qquad \omega^+(\tilde\omega)=\frac{2^a\tilde\omega-1}{3}\bmod3^7,
\]
where $a$ is the last exponent of the optimal history of depth $7$ ending at (any positive odd representative of) $\tilde\omega$, and $(2^a\tilde\omega-1)/3$ is computed from any integer representative. For $k\ge6$ and $y\in\Ostar$ define the \emph{state} $\omega_k(y)=U^6X_k(y)\bmod3^7$.

\begin{lemma}[States and lifts]\label{lem:lifts}
Let $k\ge6$, $y\in\Ostar$, $x=X_k(y)$, $t=U^6x$, and let $\sigma=V_k(y)-V_6(t)$ be the short clock of the last $k-6$ steps of the optimal history.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $X_6(t)=x$, and $\omega_k(y)$ depends only on $y\bmod3^{k+1}$.
\item If $y'\in\Ostar$ and $y'\equiv y\pmod{3^{k+1}}$, then $X_k(y')$ has the same exponent word as $x$, and $t'=U^6X_k(y')$ satisfies $t'-t=2^\sigma(y'-y)/3^{k-6}$; in particular $t'\equiv t\pmod{3^7}$, and $t'\bmod3^8$ depends only on $y'\bmod3^{k+2}$.
\item As $y'$ runs through the three residue classes modulo $3^{k+2}$ above $y\bmod3^{k+1}$, $t'\bmod3^8$ runs through the three lifts of $\omega_k(y)$, each once.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $X_6(t)=x$ is \cref{lem:opt}(c). The rest of (a) and (b) follow from \cref{lem:opt}(e) and from $y=3^{k-6}2^{-\sigma}t+\beta_\Sigma$, where $\beta_\Sigma$ is the intercept of the last $k-6$ steps. (c) The odd integers $y'=y+2\delta\cdot3^{k+1}$ ($\delta=0,1,2$) represent the three classes, and $t'=t+2^{\sigma+1}\delta\cdot3^7$; the numbers $2^{\sigma+1}\delta$ run through all residues modulo $3$.
\end{proof}

\begin{lemma}[A failed prediction lowers the increment]\label{lem:prediction}
Let $k\ge6$ and $y'\in\Ostar$. Put $x=X_k(y')$, $t'=U^6x$, $\omega=t'\bmod3^7=\omega_k(y')$ and $\tilde\omega=t'\bmod3^8$. The \emph{prediction} is the history of depth $k+1$ ending at $y'$ formed by the optimal history of depth $7$ ending at $t'$ followed by the last $k-6$ steps of the optimal history of depth $k$. Let $s=V_{k+1}(y')-V_k(y')$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If the prediction is the optimal history of depth $k+1$, then $s=\hat s(\tilde\omega)$ and $\omega_{k+1}(y')=\omega^+(\tilde\omega)$.
\item Otherwise $s\le\min\bigl(-1,\hat s(\tilde\omega)-1\bigr)$.
\end{enumerate}
\end{lemma}

\begin{proof}
For a history of depth $k+1$ ending at $y'$ with source $x'$ and short clock $S'$ put $\delta(x')=S'-V_k(y')$ and $g(x')=x-3\cdot2^{-\delta(x')}x'$. By \eqref{eq:energy} its intercept is
\begin{equation}\label{eq:normalised}
y'-3^{k+1}2^{-S'}x'=H_k(y')+3^k2^{-V_k(y')}\,g(x'),
\end{equation}
so the optimal history of depth $k+1$ is the unique maximiser of $g$. Let $x_w=X_{k+1}(y')$, so $\delta(x_w)=s$; by \cref{lem:adjacent} (with $m=k+1$, $i=0$), $g(x_w)=2^{-s}\gamma_0\in(0,2^{-s}]$.

The prediction has source $x_P=X_7(t')$ and clock $V_7(t')+\sigma$, where $\sigma=V_k(y')-V_6(t')$. By \cref{lem:lifts}(a), $X_6(t')=x$ and $V_6(t')=V_6(\omega)$, so $\delta(x_P)=V_7(\tilde\omega)-V_6(\omega)=\hat s(\tilde\omega)=:\hat s$. \Cref{lem:adjacent} applied to the endpoint $t'$ and depths $7,6$ gives $g(x_P)=2^{-\hat s}\bigl(2^{\hat s}X_6(t')-3X_7(t')\bigr)\in(0,2^{-\hat s}]$.

(a) If $x_w=x_P$, then $s=\hat s$, and $U^6x_P$ is the point of the optimal history of depth $7$ just before $t'$, namely $(2^at'-1)/3$ with $a$ its last exponent; so $\omega_{k+1}(y')=\omega^+(\tilde\omega)$.

(b) Suppose $x_w\ne x_P$; then $g(x_w)>g(x_P)$. If $s\ge0$, \cref{lem:adjacent} gives $U(x_w)=x$, so the first seven steps of the history of $x_w$ form a history of depth $7$ ending at $t'$; its intercept is at most $H_7(t')$, and by \cref{lem:words}(b) (with the common final segment) the intercept of the history of $x_w$ is at most that of the prediction, so $g(x_w)\le g(x_P)$ by \eqref{eq:normalised}, a contradiction. Hence $s\le-1$. If moreover $\hat s=-h<0$, write $s=-h'$. Since $3\cdot2^{h'}x_w\equiv0\pmod{2^{h'}}$, the number $g(x_w)\in(0,2^{h'}]$ is congruent to the odd number $x$ modulo $2^{h'}$, so $g(x_w)$ is the least positive residue of $x$ modulo $2^{h'}$; likewise $g(x_P)$ is the least positive residue of $x$ modulo $2^{h}$. If $h'\le h$, then $g(x_w)\le g(x_P)$, a contradiction. So $h'\ge h+1$, that is $s\le\hat s-1$. If $\hat s\ge1$, then $\min(-1,\hat s-1)=-1$.
\end{proof}

\subsection{The certificate}\label{sec:certificate}
Define integer functions $\Phi_j$ on $\Omega$ by $\Phi_0=0$ and
\begin{equation}\label{eq:iteration}
\Phi_{j+1}(\omega)=\sum_{\tilde\omega\text{ lift of }\omega}\max\Bigl\{3^j\hat s(\tilde\omega)+\Phi_j\bigl(\omega^+(\tilde\omega)\bigr),\ 3^j\min\bigl(-1,\hat s(\tilde\omega)-1\bigr)+\max\Phi_j\Bigr\}.
\end{equation}

\begin{proposition}[Finite computation]\label{prop:certificate}
The values $\hat s(\tilde\omega)$ lie in $\{-4,-2,-1,1,2,3,4\}$, and
\[
\min\Phi_{12}=10667687,\qquad\max\Phi_{12}=13113269,\qquad\max_{\omega\in\Omega}\bigl(\Phi_{13}(\omega)-3\Phi_{12}(\omega)\bigr)=3149007 .
\]
Consequently $\varphi=\Phi_{12}/3^{12}$ satisfies $\osc\varphi=\max\varphi-\min\varphi=2445582/531441<4.602<5$, and for every $\omega\in\Omega$
\begin{multline}\label{eq:drift}
\frac13\sum_{\tilde\omega}\max\Bigl\{\hat s(\tilde\omega)+\varphi\bigl(\omega^+(\tilde\omega)\bigr),\ \min\bigl(-1,\hat s(\tilde\omega)-1\bigr)+\max\varphi\Bigr\}-\varphi(\omega)\\
=\frac{\Phi_{13}(\omega)-3\Phi_{12}(\omega)}{3^{13}}\le\frac{3149007}{1594323}<1.9752 .
\end{multline}
\end{proposition}

The computation needs the optimal histories of depths $6$ and $7$ for all $1458+4374$ unit classes, which give the $4374$ pairs $(\hat s(\tilde\omega),\omega^+(\tilde\omega))$; after that \eqref{eq:iteration} is integer arithmetic. The maximum in \eqref{eq:drift} is attained at $\omega=467$. For the inequality \eqref{eq:drift} only the table of pairs and $\Phi_{12}$ matter; the iteration is how $\Phi_{12}$ was found. The table is described in \cref{sec:repro}.

\subsection{The tail bound}

\begin{proposition}\label{prop:tail}
Let $N\ge10^4$ and let $Y$ be uniformly distributed on the $2\cdot3^N$ residue classes modulo $3^{N+1}$ prime to $3$. Then
\[
\Pr\bigl(V_N(Y)\ge1.99N\bigr)\le\exp\Bigl(-\frac{2(0.01N-29)^2}{19^2(N-6)}\Bigr)\le e^{-10^{-7}N}.
\]
Equivalently, at most $2\cdot3^Ne^{-10^{-7}N}$ unit classes modulo $3^{N+1}$ have $V_N\ge1.99N$.
\end{proposition}

\begin{proof}
$V_N(Y)$ is well defined by \cref{lem:opt}(e). Let $\mathcal F_k$ be generated by $Y\bmod3^{k+1}$. For $6\le k\le N$, $V_k(Y)$ and $\omega_k(Y)$ are $\mathcal F_k$-measurable (\cref{lem:opt}(e), \cref{lem:lifts}(a)). For $6\le k<N$ let $\tilde\omega_k=U^6X_k(Y)\bmod3^8$, computed from a representative of $Y\bmod3^{k+2}$; it is $\mathcal F_{k+1}$-measurable, and conditionally on $\mathcal F_k$ it is uniform on the three lifts of $\omega_k(Y)$ (\cref{lem:lifts}(b),(c)). Put
\[
Z_k=\max\Bigl\{\hat s(\tilde\omega_k)+\varphi\bigl(\omega^+(\tilde\omega_k)\bigr),\ \min\bigl(-1,\hat s(\tilde\omega_k)-1\bigr)+\max\varphi\Bigr\}-\varphi\bigl(\omega_k(Y)\bigr).
\]
By \cref{lem:prediction}, in either case
\[
V_{k+1}(Y)-V_k(Y)+\varphi\bigl(\omega_{k+1}(Y)\bigr)-\varphi\bigl(\omega_k(Y)\bigr)\le Z_k .
\]
By \eqref{eq:drift}, $\mathbb E[Z_k\mid\mathcal F_k]\le1.98$. Since $-4\le\hat s\le4$, $Z_k$ takes values in $[-5,4+\osc\varphi]\subset[-10,9]$, an interval of length $19$. Summing over $6\le k<N$ and using $V_6\le24$ (\cref{lem:adjacent}) and $\osc\varphi<5$,
\[
V_N(Y)<29+\sum_{k=6}^{N-1}Z_k\le29+1.98(N-6)+M,\qquad M=\sum_{k=6}^{N-1}\bigl(Z_k-\mathbb E[Z_k\mid\mathcal F_k]\bigr).
\]
So $V_N(Y)\ge1.99N$ implies $M>0.01N-29>0$. The summands of $M$ are martingale differences that lie, given $\mathcal F_k$, in an interval of length $19$; by the Azuma--Hoeffding inequality~\cite{Hoeffding1963,Azuma1967}, $\Pr(M\ge\delta)\le\exp(-2\delta^2/(19^2(N-6)))$ for $\delta>0$. This gives the first bound. For $N\ge10^4$ we have $0.01N-29\ge0.0071N$, so the exponent is at least $2(0.0071)^2N/361>2.79\times10^{-7}N$.
\end{proof}

This is a statement about residue classes only; no independence of true orbits is assumed.

% =====================================================================
\section{Proof of Theorem~\ref{thm:main}}\label{sec:proof}

\subsection{Parameters and markers}
Let $r$ be a large integer and put
\[
\ell=\ceil{0.50001\,r},\qquad N=\floor{0.501\,r},\qquad \rho=1-3\cdot10^{-5},\qquad K=10^{-6}\ln r .
\]
For $j\ge\ell$ and $r$ large we have $\binom r{j+1}/\binom rj=(r-j)/(j+1)\le(r-\ell)/(\ell+1)\le\rho$, hence
\begin{equation}\label{eq:binomtail}
\sum_{j\ge\ell+i}\binom rj\le\binom r\ell\frac{\rho^{i}}{1-\rho}\qquad(i\ge0).
\end{equation}
We also use $\binom r\ell\ge e^{rh(\ell/r)}/(r+1)$ with $h(x)=-x\ln x-(1-x)\ln(1-x)$ (the term $\binom r\ell x^\ell(1-x)^{r-\ell}$, $x=\ell/r$, is the largest of the $r+1$ terms of $(x+1-x)^r$), and $h(\ell/r)\ge\ln2-10^{-9}$ for $r$ large, since $\ln 2-h(x)\le2.01(x-\tfrac12)^2$ near $x=\tfrac12$.

Let $\mathcal W_r$ be the set of short words of length $r$ with first letter $0$ and exactly $\ell$ ones. For $w\in\mathcal W_r$ the \emph{marker} of $w$ is $A_w=F_w(-1)$.

\begin{lemma}\label{lem:markers}
Let $u$ be a short word of length $r$ with first letter $0$ and $\ell'\ge1$ ones at positions $t_0<\dots<t_{\ell'-1}$. Then $F_u(-1)=p/2^r$ with $p=-3^{\ell'}+\sum_{j<\ell'}3^{\ell'-1-j}2^{t_j}$ odd and $3\nmid p$. Two such words with the same number of ones and the same value $F_u(-1)$ are equal.
\end{lemma}

\begin{proof}
The formula is \eqref{eq:numerator}. As $t_0\ge1$, $p$ is odd; modulo $3$ only the term $j=\ell'-1$ survives, so $3\nmid p$. If two words with ones at $(t_j)$ and $(t'_j)$ differ and $j_0$ is the first index with $t_{j_0}\ne t'_{j_0}$, say $t_{j_0}<t'_{j_0}$, then every other power of $2$ in the difference of the two numerators is divisible by $2^{t_{j_0}+1}$, so the difference has $2$-adic valuation exactly $t_{j_0}$ and is not $0$.
\end{proof}

\begin{lemma}\label{lem:many}
For $r$ large, at least $3\cdot10^{-7}\binom r\ell$ words $w\in\mathcal W_r$ have $0<A_w<1/32$.
\end{lemma}

\begin{proof}
Consider the $\binom{r-21}{\ell}$ words of $\mathcal W_r$ whose last $20$ letters are $0$, so that all ones lie in the middle segment $u$ formed by the letters $1,\dots,r-21$; choose $u$ uniformly at random with $\ell$ ones. After the first letter the value is $-1/2$. On $[-1/2,0)$ the letter $0$ maps into $[-1/4,0)$ and the letter $1$ maps into $[-1/4,1/2)$, and from $[-1/4,0)$ the letter $1$ maps into $[1/8,1/2)$; values are dyadic, so they never equal $-1/3$, and both letters preserve positivity. Hence after two ones the value is positive, and $A_w>0$ as $\ell\ge2$. After the middle segment the value is $3^\ell2^{-(r-21)}(-1/2)+\beta(u)<\beta(u)$, so $A_w<\beta(u)/2^{20}$, and $\beta(u)\le10^4$ implies $A_w<1/32$.

By \eqref{eq:numerator} with $x=0$, $\beta(u)=\tfrac13\sum\pi_t$ over the positions $t$ of ones in $u$, where $\pi_t$ is the slope $3^{\abs{\cdot}_1}2^{-\abs\cdot}$ of the suffix of $u$ starting at $t$. So $\beta(u)\le\frac13\sum_{b\ge1}\pi(b)$, where $\pi(b)$ is the slope of the suffix of length $b$, and $\sqrt{\beta(u)}\le3^{-1/2}\sum_b3^{X_b/2}2^{-b/2}$ with $X_b$ the number of ones among the last $b$ letters of $u$. Expanding $3^{X_b/2}=\prod(1+(\sqrt3-1)\mathbf 1_{\text{one}})$ over these positions and using that $d$ given positions are all ones with probability at most $\vartheta^d$, $\vartheta=\ell/(r-21)\le0.51$, we get $\mathbb E\,3^{X_b/2}\le(1+0.51(\sqrt3-1))^b$ and
\[
\mathbb E\sqrt{\beta(u)}\le\frac1{\sqrt3}\sum_{b\ge1}\Bigl(\frac{1+0.51(\sqrt3-1)}{\sqrt2}\Bigr)^b<19.5 .
\]
By Markov's inequality $\beta(u)\le10^4$ with probability at least $3/4$. Finally $\binom{r-21}\ell/\binom r\ell=\prod_{i=0}^{20}\frac{r-\ell-i}{r-i}\to(0.49999)^{21}>4.7\times10^{-7}$, and different words give different markers by \cref{lem:markers}.
\end{proof}

For a marker $A=p/2^r$ let $L(A)$ be the largest number of ones in a short word $u$ of length $r$ with first letter $0$ and $F_u(-1)=A$, let $w_*(A)$ be this word (unique by \cref{lem:markers}) and put $\Delta(A)=r-L(A)$. As $3\nmid p$, $A$ is a $3$-adic unit, and $V_k(A)$, $H_k(A)$, $W_k(A)=V_k(A)-k$ denote the optimal data of the unit class $A\bmod3^{k+1}$ (\cref{lem:opt}(e)).

\begin{lemma}\label{lem:survive}
For $r$ large, the set $\mathcal A_r$ of markers $A=A_w$, $w\in\mathcal W_r$, with $0<A<1/32$, $L(A)\le0.5001r$ and $V_N(A)<1.99N$ has at least $2\cdot10^{-7}\binom r\ell$ elements. Every $A\in\mathcal A_r$ satisfies
\begin{equation}\label{eq:three}
\ell\le L(A)<N,\qquad W_N(A)<0.99N<\Delta(A).
\end{equation}
\end{lemma}

\begin{proof}
A marker with $L(A)=j$ determines the word $w_*(A)$ with $j$ ones, so by \eqref{eq:binomtail} at most $\binom r\ell\rho^{\ceil{0.5001r}-\ell}/(1-\rho)=o(\binom r\ell)$ markers have $L(A)>0.5001r$. The markers with $V_N(A)\ge1.99N$ have $p$ in $(0,2^r)$ and $p\,2^{-r}\bmod3^{N+1}$ in a set of at most $2\cdot3^Ne^{-10^{-7}N}$ classes (\cref{prop:tail}; $N\ge10^4$). Each class contains at most $2^r/3^{N+1}+1$ such $p$, so their number is at most $(2^r+3^{N+1})e^{-10^{-7}N}$. Divided by $\binom r\ell\ge2^re^{-10^{-9}r}/(r+1)$ this is at most $(r+1)(1+3^{N+1}2^{-r})e^{10^{-9}r-10^{-7}N}\to0$, since $10^{-7}N\ge5.0\times10^{-8}r$ and $3^{N+1}2^{-r}\to0$. Together with \cref{lem:many} this gives the size of $\mathcal A_r$. For \eqref{eq:three}: $L\ge\ell$ because $A=A_w$ with $w\in\mathcal W_r$; $0.5001r<\floor{0.501r}$ for $r$ large; and $W_N=V_N-N<0.99N\le0.496r<0.4999r\le\Delta$.
\end{proof}

From now on fix $A=p/2^r\in\mathcal A_r$ and write $L=L(A)$, $w_*=w_*(A)$, $\Delta=\Delta(A)$.

\subsection{Designated histories and competitors}
For $k>L$ the \emph{designated word} of depth $k$ is $u_k=1^{k-L}w_*$. It has length $k+\Delta$, exactly $k$ ones and first letter $1$, so it is the short word of an exponent word of depth $k$ and short clock $k+\Delta$. As $f_1(-1)=-1$, $F_{u_k}(-1)=F_{w_*}(-1)=A$, so
\[
F_{u_k}(x)=A+3^k2^{-(k+\Delta)}(x+1),\qquad \beta_*(k):=\beta(u_k)=A+\lambda^k2^{-\Delta}.
\]

\begin{lemma}[Designated histories are real]\label{lem:designated}
Let $k>L$ and let $y$ be an odd positive integer with $y\equiv A\pmod{3^{k+1}}$. Then $y\in\Ostar$, and
\[
z=-1+2^{k+\Delta}\frac{y-A}{3^k}=-1+2^{k-L}\,\frac{2^ry-p}{3^k}
\]
is the source of a history of depth $k$ ending at $y$ with short word $u_k$, short clock $k+\Delta$ and intercept $\beta_*(k)$. In particular $H_k(A)\ge\beta_*(k)$.
\end{lemma}

\begin{proof}
$3\nmid y$ as $3\nmid p$. We have $2^ry\equiv p\pmod{3^{k+1}}$, so $(2^ry-p)/3^k$ is a multiple of $3$; it is odd, since $2^ry-p$ is odd, and positive, since $y\ge1>A$. Hence $z+1=2^{k-L}\cdot(\text{odd positive multiple of }3)$, so $z$ is odd (as $k-L\ge1$), $z\equiv2\pmod3$ and $z\ge3\cdot2^{k-L}-1>0$. As $F_{u_k}(z)=y$ is odd, \cref{cor:realise} applies.
\end{proof}

\begin{lemma}[Competitors]\label{lem:competitor}
Let $k\ge1$, let $y$ be an odd positive integer with $y\equiv A\pmod{3^{k+1}}$, and consider a history of depth $k$ ending at $y$ with source $z$, short word $u$, short clock $S$ and intercept $\beta$. \emph{Assume} $\beta>A$ and $S>r$. Then:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\nu:=2^S(\beta-A)/3^k$ is an odd positive integer prime to $3$.
\item Let $\nu_j=\Tm^j(\nu)$ and $n=S-r\ge1$. The first $n$ letters of $u$ are the parities of $\nu_0,\dots,\nu_{n-1}$, the letter $u_n$ differs from the parity of $\nu_n$, and the tail $w'=u_n\cdots u_{S-1}$ (of length $r$) satisfies $F_{w'}(-\nu_n)=A$.
\item Let $\eta$ be the number of zeros among the first $n$ letters of $u$ and $\ell'=\abs{w'}_1$. Then $k=n-\eta+\ell'$, $S-k=\eta+r-\ell'$, and
\begin{equation}\label{eq:competitor}
A=\beta(w')-3^{\ell'}2^{-r}\nu_n,\qquad \beta-A=\lambda^k\nu\,2^{-(\eta+r-\ell')}=3^{\ell'}2^{-r}\nu_n\prod_{\zeta}\Bigl(1-\frac1{3\zeta}\Bigr)^{-1},
\end{equation}
where $\zeta$ runs over the odd numbers among $\nu_0,\dots,\nu_{n-1}$ (with multiplicity).
\end{enumerate}
\end{lemma}

\begin{proof}
(a) From $y=3^k2^{-S}z+\beta$ we get $\nu=2^{S-r}(2^ry-p)/3^k-z$. Here $(2^ry-p)/3^k\in3\Z$ and $S-r\ge1$, so $\nu\in\Z$ and $\nu\equiv-z$ modulo $2$ and modulo $3$. So $\nu$ is odd and prime to $3$, and $\nu>0$ as $\beta>A$.

(b) $F_u(-\nu)=-3^k2^{-S}\nu+\beta=A$, so $G_u(\nu)=-A$, whose $2$-adic valuation is $-r<0$. By \cref{lem:parity} for $G$ and $\Tm$, the parities of $\nu_0,\dots,\nu_{S-1}$ do not all agree with $u$, and the first disagreement is at $j_0$ with $S-j_0=r$, so $j_0=n$. By \cref{lem:parity}(a) the first $n$ letters of $u$ map $\nu$ to $\nu_n$, hence $G_{w'}(\nu_n)=G_u(\nu)=-A$, that is $F_{w'}(-\nu_n)=A$.

(c) Counting ones and zeros gives the first two identities. The first formula in \eqref{eq:competitor} is $F_{w'}(-\nu_n)=A$ written out, and the second is the definition of $\nu$. For the third, an even step halves and an odd step maps $\zeta$ to $\tfrac32\zeta(1-1/(3\zeta))$, so $\nu_n=3^{n-\eta}2^{-n}\nu\prod_\zeta(1-1/(3\zeta))$; multiply by $3^{\ell'}2^{-r}$ and use $\ell'+n-\eta=k$ and $r+n=S$.
\end{proof}

\begin{lemma}[Comparison]\label{lem:compare}
In the situation of \cref{lem:competitor}:
\begin{enumerate}[label=\textup{(\alph*)}]
\item if $\nu_n=1$, then $\beta\le A+\lambda^k2^{-\Delta}$, with equality only if $k>L$ and the history is the designated one;
\item if $\nu_n>1$, then $\beta-A<\lambda^r(9/8)^k$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $u_n$ differs from the parity of $\nu_n=1$, so $u_n=0$, and $w'$ is a word of length $r$ with first letter $0$ and $F_{w'}(-1)=A$; hence $\ell'\le L$. Along the $\Tm$-orbit, an odd step does not decrease a positive value and an even step halves it, so $1=\nu_n\ge\nu2^{-\eta}$; if $\nu>1$ the first step is odd with input $\nu>1$ and increases it strictly, so $\nu<2^\eta$. If $\nu=1$ then all $\nu_j=1$ and $\eta=0$. In both cases \eqref{eq:competitor} gives $\beta-A\le\lambda^k2^{-(r-\ell')}\le\lambda^k2^{-\Delta}$, and equality forces $\nu=1$, $\eta=0$ and $\ell'=L$, so $w'=w_*$ by \cref{lem:markers} and $u=1^nw_*$ with $n=k-L\ge1$. The source is then determined by $u$ and $y$.

(b) If $\nu_n>1$, no $\nu_j$ ($j\le n$) equals $1$, because $\Tm(1)=1$; so each odd $\zeta\ge3$ and each factor in \eqref{eq:competitor} is at most $9/8$. There are $n-\eta=k-\ell'\le k$ factors, and $3^{\ell'}2^{-r}\nu_n=\beta(w')-A<\beta(w')$ (as $A>0$), while $\beta(w')\le\lambda^r-1$ by \eqref{eq:shortbound}.
\end{proof}

\begin{lemma}[First winning depth]\label{lem:firstwin}
For $r$ large the following holds. Let $m=\min\{k>L:\ \text{the designated history is optimal at depth }k\}$, the optimality referring to the class $A\bmod3^{k+1}$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $m$ exists and $0.8r<m\le4r$; moreover $W_m(A)=\Delta$.
\item Let $k=m-1$. Then $1<2^\Delta\lambda^{-k}(H_k(A)-A)<\lambda$, $H_k(A)-A\ge1/32$, and $V_k(A)>r$.
\item Let $\kappa=W_{m-1}(A)-\Delta$, and apply \cref{lem:competitor} to the optimal history of depth $m-1$ ending at an odd positive $y\equiv A\pmod{3^m}$. Then $2^\kappa<\nu<\lambda2^\kappa$, $\kappa\ge2$, $\nu_n>1$, $n=m-1-L+\kappa$ and $\ell'=L-\kappa+\eta$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) At depth $4r$ every history has $S\ge4r>r$. Histories with $\beta\le A$ are beaten by the designated one, since $\beta_*(4r)>A$. For a history with $\beta>A$ other than the designated one, \cref{lem:compare} gives either $\beta<\beta_*(4r)$, or $\beta-A<\lambda^r(9/8)^{4r}$; and $\lambda^r(9/8)^{4r}2^\Delta\le3^r(9/8)^{4r}<(4.81)^r<\lambda^{4r}$, so again $\beta<\beta_*(4r)$. Hence the designated history is optimal at depth $4r>L$, and $m\le4r$. For $L<k\le0.8r$, $\beta_*(k)<1/32+\lambda^{0.8r}2^{-0.4999r}<1/32+2^{-0.03r}\le1/16\le H_k(A)$, so the designated history is not optimal and $m>0.8r$. At depth $m$ the optimal clock is $m+\Delta$.

(b) As $m-1>L$, the designated history of depth $k=m-1$ exists and is not optimal, so $H_k(A)>\beta_*(k)$; and $H_k(A)<H_m(A)=\beta_*(m)$ by \cref{lem:opt}(f). This is the first claim. Also $H_k(A)-A\ge1/16-1/32$. If $V_k(A)\le r$, then for the optimal source $z$ of an odd positive lift $y$, $2^r(H_k-A)=(2^ry-p)-3^k2^{r-V_k}z$ is a positive multiple of $3^k$, so $H_k-A\ge3^k2^{-r}=\lambda^{k+1}2^{-\Delta}\cdot2^{k-L+1}/3>\lambda^{k+1}2^{-\Delta}$ (as $k-L\ge1$), contradicting the first claim.

(c) By (b), \cref{lem:competitor} applies. Since $V_{m-1}=m-1+\Delta+\kappa$, we get $\nu=2^{\kappa}\cdot2^\Delta\lambda^{-k}(H_k-A)\in(2^\kappa,\lambda2^\kappa)$. This open interval contains no integer if $\kappa\le1$ (for $\kappa\le0$ it lies in $(0,3/2)$ and misses $1$; for $\kappa=1$ it is $(2,3)$), so $\kappa\ge2$. As $H_k>\beta_*(k)$, \cref{lem:compare}(a) excludes $\nu_n=1$. Finally $n=V_{m-1}-r=m-1-L+\kappa$, and $\ell'=L-\kappa+\eta$ follows from $S-k=\eta+r-\ell'$.
\end{proof}

\subsection{Small first jumps are rare}
Recall $K=10^{-6}\ln r$. Call $A\in\mathcal A_r$ \emph{bad} if $\kappa(A)\le K$.

\begin{lemma}\label{lem:manyeven}
For $r$ large, every bad $A$ has $\eta\ge(\ln r)/2$.
\end{lemma}

\begin{proof}
By \cref{lem:firstwin}, $n=m-1-L+\kappa>0.8r-1-0.5001r+2>0.29r$, and $\nu<\lambda2^\kappa\le2^{K+1}$. All $\nu_j$ ($j\le n$) exceed $1$. A run of $g$ consecutive odd $\Tm$-steps starting at $\zeta$ satisfies $\zeta_i-1=\lambda^i(\zeta-1)$, so integrality forces $2^g\mid\zeta-1$, whence $g\le\log_2(\zeta-1)$, and the run ends at $1+\lambda^g(\zeta-1)\le\zeta^{1+\log_2\lambda}<\zeta^2$. Even steps decrease the value. The odd steps form at most $\eta+1$ maximal runs, the first starting at $\nu$; so the $i$-th run starts at a value at most $\nu^{2^i}$ and has length less than $2^i\log_2\nu$. Hence $n<\eta+2^{\eta+1}\log_2\nu<\eta+2^{\eta+1}(K+1)$. If $\eta<(\ln r)/2$, then $2^{\eta+1}<2r^{(\ln2)/2}<2r^{0.35}$ and $n=o(r)$, a contradiction for $r$ large.
\end{proof}

\begin{lemma}[Cut points]\label{lem:cuts}
For a bad $A$, the data $(\nu,n,w')$ of \cref{lem:firstwin}(c) determine $A$. Given $\nu$, $\eta$ and $w'$, at most $1+\log_{4/3}(1+2^{\eta+1})\le6(\eta+1)$ values of $n$ can occur.
\end{lemma}

\begin{proof}
$A=F_{w'}(-\Tm^n\nu)$. For the second claim, first $\beta(w')-A=3^{\ell'}2^{-r}\nu_n\in[\beta(w')-1/32,\beta(w')]$ as $0<A<1/32$. Second, by \eqref{eq:competitor} and \cref{lem:firstwin}(b), $\beta(w')-A=(H_{m-1}-A)\prod_\zeta(1-1/(3\zeta))\ge\frac1{32}\prod_\zeta(1-1/(3\zeta))$. Along a run of $g$ odd steps starting at $\zeta\ge3$ the product telescopes to $(2/3)^g\zeta_g/\zeta=(\zeta-1+\lambda^{-g})/\zeta>1/2$; there are at most $\eta+1$ runs, so $\beta(w')-A\ge2^{-\eta-1}/32$. Hence $3^{\ell'}2^{-r}\nu_n$, with $\ell'=\abs{w'}_1$ fixed, lies in an interval whose endpoints have ratio at most $1+2^{\eta+1}$. The times $n$ at which the $\Tm$-orbit of $\nu$ has had exactly $\eta$ even steps form an interval of integers, and between two consecutive such times the step is odd; when $\nu_n>1$ this odd input is at least $3$ and the step multiplies the value by $(3\zeta-1)/(2\zeta)\ge4/3$. So at most $1+\log_{4/3}(1+2^{\eta+1})$ admissible times have $\nu_n$ in that interval. Finally $\log_{4/3}(1+2^{\eta+1})\le2.41(\eta+2)$, and $1+2.41(\eta+2)\le6(\eta+1)$ for $\eta\ge0$.
\end{proof}

\begin{proposition}\label{prop:rare}
For $r$ large, the number of bad markers is at most
\[
3\,r^{-1.43\times10^{-5}}\Bigl(\frac{\ln r+4}{(1-\rho)^2}+\frac1{(1-\rho)^3}\Bigr)\binom r\ell ,
\]
which is $o\bigl(\binom r\ell\bigr)$.
\end{proposition}

\begin{proof}
A bad marker determines $(\kappa,\nu,\eta,n,w')$ with $2\le\kappa\le K$, $\nu$ one of the $2^{\kappa-2}$ odd integers in $(2^\kappa,\tfrac32 2^\kappa)$, $\eta\ge\eta_0:=\ceil{(\ln r)/2}$ (\cref{lem:manyeven}), and $\abs{w'}_1=\ell'=L-\kappa+\eta\ge\ell+\eta-\kappa$, where $\eta-\kappa\ge0$. By \eqref{eq:binomtail} there are at most $\binom r\ell\rho^{\eta-\kappa}/(1-\rho)$ such $w'$; by \cref{lem:cuts} at most $6(\eta+1)$ values of $n$; and $A$ is determined by $(\nu,n,w')$. So the number of bad markers is at most
\[
\frac{\binom r\ell}{1-\rho}\sum_{\kappa\le K}2^{\kappa-2}\rho^{-\kappa}\sum_{\eta\ge\eta_0}6(\eta+1)\rho^{\eta}
\le\frac{3\binom r\ell}{1-\rho}\Bigl(\frac2\rho\Bigr)^{K}\rho^{\eta_0}\Bigl(\frac{\eta_0+1}{1-\rho}+\frac1{(1-\rho)^2}\Bigr),
\]
using $\sum_{\kappa\le K}(2/\rho)^\kappa\le2(2/\rho)^K$. Now $(2/\rho)^K\rho^{\eta_0}\le r^{10^{-6}\ln(2/\rho)+\frac12\ln\rho}$, and $10^{-6}(\ln2-\ln\rho)+\tfrac12\ln\rho<-1.43\times10^{-5}$.
\end{proof}

\subsection{The first strict crossing}
\begin{proof}[Proof of \cref{thm:main}]
Let $r$ be large. By \cref{lem:survive} and \cref{prop:rare} there is $A\in\mathcal A_r$ that is not bad; fix it, with $L,\Delta,w_*,m$ as above, so $\kappa=W_{m-1}(A)-\Delta>K$. Let $\mathcal C$ be the class of $A$ modulo $3^{m+1}$; it consists of units. Let $y\in\mathcal C$ be odd and positive. For $k\le m$ the optimal data of $y$ at depth $k$ are those of $A\bmod3^{k+1}$ (\cref{lem:opt}(e)). Hence $W_m(y)=\Delta$, $W_{m-1}(y)=\Delta+\kappa$ and $s_0=V_m-V_{m-1}=1-\kappa<0$.

The source $x_0=X_m(y)$ is the designated source of depth $m$ (\cref{lem:designated}); its true orbit follows $u_m=1^{m-L}w_*$. In terms of $U$-steps, the first $m-L-1$ letters $1$ are steps with exponent $1$, and the $(m-L)$-th letter $1$ is grouped with the leading zero of $w_*$. So $a_0=\dots=a_{m-L-2}=1$ and, by \cref{prop:crossing}(e), $R_i=W_{m-i}(y)-\Delta$ for $0\le i\le m-L-1$.

Let $j_*=\max\{k\in[N,m-1]:W_k(A)<\Delta\}$. The set is non-empty by \eqref{eq:three}, as $N<0.8r<m$, and $j_*\le m-2$ because $W_{m-1}=\Delta+\kappa>\Delta$. Moreover $j_*\ge N>L$, so $m-j_*\le m-L-1$. For $1\le i<m-j_*$ we have $j_*<m-i\le m-1$, hence $W_{m-i}\ge\Delta$ and $R_i\ge0$; and $R_{m-j_*}=W_{j_*}-\Delta<0$. Therefore $\tau=m-j_*$, and $a_i=1$ for $i<\tau$ because $\tau-1\le m-L-2$. By \cref{prop:crossing}(b), $B_\tau=-R_\tau=\Delta-W_{j_*}\in\{1,2,3\}$. Finally $J_\tau\ge1-s_0=\kappa>K=10^{-6}\ln r$, because $i=0$ contributes $1-s_0$ to $J_\tau$. The depth satisfies $0.8r<m\le4r$ by \cref{lem:firstwin}(a).
\end{proof}

% =====================================================================
\section{Remarks on the construction}\label{sec:remarks}

\begin{remark}[Effectivity]\label{rem:effective}
Every largeness condition on $r$ in \cref{sec:proof} is explicit. The binding one is that the bad markers of \cref{prop:rare} be fewer than the markers of \cref{lem:survive}: the surviving proportion is about $(3/4)(0.49999)^{21}\approx3.6\times10^{-7}$, while the bound of \cref{prop:rare} decays only like $r^{-1.43\times10^{-5}}$ against constants of order $(1-\rho)^{-3}\approx3.7\times10^{13}$. A rough, unoptimised evaluation of these two bounds shows that they first give a surviving marker when $\ln r$ is of order $3.7\times10^6$; the other conditions (for example $N\ge10^4$, $\vartheta\le0.51$, $0.5001r<N$, and the two discards of \cref{lem:survive}) hold much earlier. At that scale the theorem guarantees $J_\tau>3.7$ only, and $J_\tau>12$ requires $10^{-6}\ln r>12$, that is $\ln r>1.2\times10^7$. The constant $10^{-6}$ can be replaced by any $c<2.16\times10^{-5}$ without changing the argument, which does not change this picture. The narrow margin between the certified drift bound $3149007/1594323\approx1.97514$ and the threshold $1.99$ in \cref{lem:survive} is another reason why the construction is purely asymptotic: at depth $16$ the average of $V_{16}/16$ over all unit classes is already about $1.978$.
\end{remark}

\begin{remark}[Which budget]\label{rem:whichb}
In the proof, $\tau-1=m-j_*-1$ and $s_{\tau-1}=V_{j_*+1}-V_{j_*}=W_{j_*+1}-W_{j_*}+1$, so
\[
B_\tau=s_{\tau-1}-1-\bigl(W_{j_*+1}-\Delta\bigr),\qquad W_{j_*+1}-\Delta\ge0 .
\]
Thus $B_\tau=1$ exactly when the last step of $W$ across the level $\Delta$ starts at $\Delta-1$; the cases $(s_{\tau-1},W_{j_*+1}-\Delta)=(3,0),(4,1),(4,0)$ give $B_\tau=2,2,3$. The counting argument controls $W_N$ and $W_{m-1}$ but not the size of the last step across $\Delta$, so it cannot force $B_\tau=1$. This is why \cref{thm:main} leaves the budget unspecified and does not answer \QO.
\end{remark}

\begin{remark}[Small parameters]\label{rem:small}
For $r\le1000$ the requirement $L<N$ in \eqref{eq:three} cannot hold at all: $N=\floor{0.501r}<0.50001r+1$, so $N\le\ell\le L$ (a direct check shows that $N\le\ell$ for all $r\le1500$). The construction of \cref{sec:proof} is therefore void for such $r$. Computations that run the construction at small $r$ with modified parameters can illustrate its mechanism, but they are not instances of \cref{thm:main}, and none is used here.
\end{remark}

% =====================================================================
\section{The budget-one question}\label{sec:budget}

\subsection{Two samples}
\Cref{tab:witness} lists the data of the two samples of \cref{prop:budget}(a). In both, all true exponents before $\tau$ are $1$, so $B_\tau=1$ by \cref{prop:crossing}(d). In the first sample $R_6=0$, which is not a strict crossing; cutting there would give the wrong value. The true orbits of the two sources reach $1$ after $113$ and $68$ odd steps.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}lllll@{}}
\toprule
$(m,y)$ & $x_0=X_m(y)$ & $(s_0,\dots,s_{\tau-1})$ & $(R_0,\dots,R_\tau)$ & $(\tau,J_\tau,B_\tau)$\\
\midrule
$(13,\,318203)$ & $418559$ & $(-5,2,2,1,2,4,2)$ & $(0,6,5,4,4,3,0,-1)$ & $(7,6,1)$\\
$(16,\,5439299)$ & $16959487$ & $(-3,-1,-2,4,3,-2,4,2,2,4)$ & $(0,4,6,9,6,4,7,4,3,2,-1)$ & $(10,12,1)$\\
\bottomrule
\end{tabular}
\caption{Two samples with $B_\tau=1$ and $J_\tau>5$.}\label{tab:witness}
\end{table}

\subsection{Exhaustive data}
\Cref{tab:sweep} summarises an exhaustive computation over all $2\cdot3^m$ unit classes $y\bmod3^{m+1}$ for $m\le16$, in exact integer arithmetic. Depth $13$ is the first depth with $B_\tau=1$ and $J_\tau>5$. At depth $16$ the largest value of $J_\tau/B_\tau$ is $12$. These numbers say nothing about boundedness.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}rrrrrr@{}}
\toprule
$m$ & unit classes & $s_0<0$ & $B_\tau=1$ & $B_\tau=1$, $J_\tau>5$ & $\max J_\tau$ at $B_\tau=1$\\
\midrule
12 & 1{,}062{,}882 & 98{,}748 & 1{,}220 & 0 & 5\\
13 & 3{,}188{,}646 & 299{,}164 & 3{,}864 & 4 & 6\\
14 & 9{,}565{,}938 & 905{,}228 & 12{,}120 & 28 & 7\\
15 & 28{,}697{,}814 & 2{,}735{,}494 & 37{,}638 & 152 & 9\\
16 & 86{,}093{,}442 & 8{,}257{,}996 & 115{,}676 & 724 & 12\\
\bottomrule
\end{tabular}
\caption{Exhaustive counts at depths $12\le m\le16$; two independent programs agree on all depths $1\le m\le16$.}\label{tab:sweep}
\end{table}

\subsection{Bounded cost and bounded crossing time}
\begin{proposition}\label{prop:equiv}
Let $(m,y)$ be a sample with $s_0<0$ and $a_0=\dots=a_{\tau-1}=1$; write $J=J_\tau$, $B=B_\tau$ and $\mu=\log_2\lambda$. Then
\[
J\le3\tau-B,\qquad \tau\le P\,(J+1)(1+\mu)^{P}\quad\text{with }P=\tfrac32J+B .
\]
In particular, on samples with $B_\tau=1$, $J_\tau$ is bounded if and only if $\tau$ is bounded.
\end{proposition}

\begin{proof}
The first inequality is \cref{prop:crossing}(c). For $0\le i\le\tau$ put $\psi_i=d_i+2^{R_i}=2^{R_i}(z_i+1)-x_i$. Then $\psi_0=1$; for $1\le i\le\tau-1$, $R_i\ge0$ and $d_i>0$ are integers, so $\psi_i\ge2$ is an integer. Since $a_i=1$, \cref{prop:crossing}(a) gives $2^{s_i}\psi_{i+1}=3\psi_i-\gamma_i<3\psi_i$, so $\psi_i\le3^i2^{-\sum_{j<i}s_j}=\lambda^i2^{R_i}\le\lambda^i2^{J}$, because $R_i=\sum_{j<i}(1-s_j)\le J_i\le J$.

Suppose $s_i=\dots=s_{i+g-1}=1$ with $g\ge1$. Then $i\ge1$ (as $s_0<0$) and $i+g\le\tau-1$ (as $R_\tau<0\le R_{\tau-1}$ forces $s_{\tau-1}\ge2$). For $s=1$ the edge is direct with $\gamma=1$, so $\psi_{j+1}-1=\lambda(\psi_j-1)$ and $\psi_{i+g}-1=\lambda^g(\psi_i-1)$. Integrality forces $2^g\mid\psi_i-1$, so $2^g<\psi_i\le\lambda^i2^J$ and $g<J+i\mu$.

The indices $i<\tau$ with $s_i\ne1$ are the jumps, each contributing at least $2$ to $J$, and the $i$ with $s_i\ge2$, each contributing at least $1$ to $J+B$ by \cref{prop:crossing}(c); so there are at most $P$ of them, and index $0$ is one of them. Read $s_0,\dots,s_{\tau-1}$ as $P'\le P$ blocks, each an index with $s_i\ne1$ followed by a maximal run of ones. If $l$ indices precede a block, the block has length at most $1+J+(l+1)\mu$, so $l\mapsto(1+\mu)(l+1)+J\le(1+\mu)l+(1+\mu)(J+1)$ bounds the count after it. Starting from $l=0$, after $P'$ blocks $\tau\le(1+\mu)(J+1)\sum_{t<P'}(1+\mu)^t\le P(J+1)(1+\mu)^P$.
\end{proof}

\subsection{Status}
\Cref{prop:budget}(a) is \cref{tab:witness}, and (b) is \cref{prop:equiv}. The bound $J_\tau\le5$ at $B_\tau=1$, suggested by the earlier screening up to depth $12$, is therefore false. We do not know whether $\sup\{J_\tau:B_\tau=1\}$ is finite: \cref{thm:main} does not fix $B_\tau$ (\cref{rem:whichb}), and finite data neither support nor refute boundedness. A positive answer to \QO\ would not restore \QU.

% =====================================================================
\section{Reproducibility}\label{sec:repro}

All paths below are relative to the directory \file{supplement/crossing_note/} of the release (Zenodo version~2.0, \url{https://doi.org/10.5281/zenodo.25935824}). The programs use only the Python~3 standard library and a C11 compiler with \texttt{unsigned \_\_int128}; they were run with Python~3.11 and Apple clang~21 on arm64, single-threaded.

\begin{itemize}[leftmargin=1.5em]
\item \file{finite_table.tsv}: the certificate of \cref{prop:certificate}, one row per state $\omega\in\Omega$ ($1458$ rows plus a header). Columns: \texttt{state} $=\omega$; \texttt{F} $=\Phi_{12}(\omega)$; \texttt{s0,u0,s1,u1,s2,u2} $=(\hat s(\tilde\omega),\omega^+(\tilde\omega))$ for the lifts $\tilde\omega=\omega+j\cdot3^7$, $j=0,1,2$; \texttt{G\_minus\_3F} $=\Phi_{13}(\omega)-3\Phi_{12}(\omega)$. SHA-256: \texttt{383e32daa28706fe4be1185029e5daf42ad7cee7631cb88c6c063e8d2b44a1be}.
\item \file{check/uc_core.py}: two optimisers written from the definitions, a recursion over residues modulo $3^{k+1}$ with exponents $a\le k+4$ (\cref{lem:opt}), and a branch and bound over integers that uses only $\beta\le\lambda^j-1$ for the unread part (\cref{lem:words}(a)); intercepts are exact.
\item \file{check/cert_recompute.py}: recomputes the optimal histories of depths $6$ and $7$ for all unit classes by both methods, the $4374$ pairs $(\hat s,\omega^+)$, $\Phi_{12}$ and $\Phi_{13}-3\Phi_{12}$, compares them with the table row by row, and checks \eqref{eq:drift} directly with the table's $\Phi_{12}$ and its own pairs (about one second).
\item \file{check/witness_check.py}: the samples of \cref{tab:witness} and \cref{ex:controls}, solved at every depth $k\le m$ by both methods, with the inequalities of \cref{lem:adjacent} checked along the way (about one second).
\item \file{check/lemma1_check.py}: an exhaustive check of \cref{lem:prediction} for all transitions $k\to k+1$ with $6\le k\le12$ (up to $3{,}188{,}646$ classes; under a minute). No violation occurs. At $6\to7$ every prediction is optimal (the prediction is then the optimal history itself), and at each of the transitions $7\to8,\dots,12\to13$ the bound in (b) is attained. This check is not used in the proof.
\item \file{check/r2_sweep.c}: the exhaustive computation of \cref{tab:sweep}, with intercepts stored exactly as $H_k\cdot2^{5k}$ in $128$-bit integers (about one minute of CPU time for $m\le16$).
\item \file{check/r0_estimate.py}: the rough evaluation of \cref{rem:effective}.
\item \file{check/*.log}: the outputs of the runs of 3~January 2027.
\end{itemize}

\noindent Commands, from \file{supplement/crossing_note/}:
\begin{verbatim}
python3 check/cert_recompute.py finite_table.tsv
python3 check/witness_check.py
python3 check/lemma1_check.py 13
cc -O2 -std=c11 -o r2_sweep check/r2_sweep.c && ./r2_sweep 16
python3 check/r0_estimate.py
\end{verbatim}

The certificate was first produced by a separate generator that runs \eqref{eq:iteration} in rational arithmetic, and it was checked in the original work by a forward enumeration of the exponent words of depths $6$ and $7$. The data of \cref{tab:sweep} were first obtained by another program. These original programs (\file{original/src/drift.py}, \file{original/src/review.py}, \file{original/src/sweep.cpp} and \file{original/src/sweep.sh}) were written by the project's research agent. They are shipped in \file{original/} as project code, with the logs of their runs of 1~January~2027, and they were not rerun for this release. The check programs listed above use none of them; they reproduce the table without differences, and \file{check/r2_sweep.c} agrees with the first sweep in every reported field of \cref{tab:sweep} for $1\le m\le16$.

% =====================================================================
\subsection*{Use of generative AI}
Generative AI systems assisted with the proofs, implemented the code, and drafted this manuscript: Anthropic's Claude models and OpenAI's GPT-6.3 Astra. The independent reviews and checks described in \cref{sec:status,sec:repro} were carried out by separate AI agents, not by human referees. The author has read parts of the proofs. No AI system is an author.

\subsection*{Competing interests}
The author declares no competing interests.

\subsection*{Data availability and licences}
The certificate and the programs are in \file{supplement/crossing_note/} of the release (Zenodo version~2.0, \url{https://doi.org/10.5281/zenodo.25935824}). The paper is released under the Creative Commons Attribution 4.0 International licence (CC~BY~4.0); the programs, including the original programs in \file{original/}, under the Apache License~2.0; the table and the logs under CC~BY~4.0.

\renewcommand{\bibfont}{\small}
\setlength{\bibsep}{2pt plus 1pt}
\bibliographystyle{plainnat}
\bibliography{refs}

\enlargethispage{5\baselineskip}
\end{document}